\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[left=2.5cm,right=2.5cm,top=2.7cm,bottom=2.7cm]{geometry}
\usepackage{microtype,xurl,xcolor}
\definecolor{DeepBlue}{HTML}{173F67}
\definecolor{DeepTeal}{HTML}{137B80}
\usepackage[colorlinks=true,linkcolor=DeepBlue,citecolor=DeepTeal,urlcolor=DeepTeal]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Bl}{Bl}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Inn}{Inn}
\DeclareMathOperator{\Out}{Out}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Inf}{Inf}
\DeclareMathOperator{\Syl}{Syl}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\SU}{SU}
\makeatletter
\def\section{\@startsection{section}{1}\z@
  {1.5\linespacing\@plus\linespacing}{.5\linespacing}
  {\normalfont\scshape\centering}}
\def\subsection{\@startsection{subsection}{2}\z@
  {.7\linespacing\@plus.7\linespacing}{.3\linespacing}
  {\normalfont\bfseries}}
\makeatother

\title[iAM for $G_2(q)$ and ${}^3D_4(q)$]{The inductive Alperin--McKay condition for $G_2(q)$ and ${}^3D_4(q)$}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{tangqy24@mails.tsinghua.edu.cn}
\date{November 14, 2026}
\hypersetup{pdftitle={The inductive Alperin--McKay condition for G2 and 3D4},
pdfauthor={Qiyue Tang},
pdfsubject={The inductive Alperin--McKay condition in types G2 and 3D4}}

\begin{document}
\begin{abstract}
We verify the inductive Alperin--McKay condition for
$G_2(q)$ ($q\geq3$) and ${}^3D_4(q)$ ($q\geq2$)
at every odd prime.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:introduction}

The Alperin--McKay conjecture relates the ordinary irreducible
characters in a block of a finite group to characters of a local
subgroup. McKay's 1972 paper~\cite{McKay72} initiated the study
of the number of irreducible characters of odd degree.
Alperin formulated the blockwise conjecture in his account of
the main problems of block theory~\cite{Alperin76}.
Let $\ell$ be a prime, let $B$ be an $\ell$-block of a finite
group $G$, and let $D$ be a defect group of $B$. For a positive
integer $n$, write $n_\ell$ for its $\ell$-part. A character
$\chi\in\Irr(B)$ has height zero when
$\chi(1)_\ell=|G:D|_\ell$; denote the set of such characters
by $\Irr_0(B)$. If $b$ is the Brauer correspondent of $B$ in
$N_G(D)$, the conjecture asserts that
\[
                         |\Irr_0(B)|=|\Irr_0(b)|.
\]
Thus the local subgroup is determined by the defect group of
the individual block.

For the ordinary McKay conjecture, Isaacs--Malle--Navarro
reduced the character-counting equality to conditions on
finite simple groups in 2007~\cite{IMN07}.
Malle--Sp\"ath proved the odd-degree case in
2016~\cite{MS16}. Cabanes--Sp\"ath subsequently completed
the proof for all primes~\cite{CS26}; their theorem also
gives a bijection equivariant under the automorphisms
stabilizing the Sylow subgroup. In the blockwise problem,
the correspondence must retain the individual block and
its defect group.

Sp\"ath's 2013 reduction theorem~\cite{Spaeth13AM} reduces the
Alperin--McKay conjecture to the inductive Alperin--McKay condition (iAM) for the
universal covering groups of nonabelian finite simple groups.
The inductive condition requires an automorphism-equivariant
bijection, preservation of central characters, and a block
compatibility condition for characters in intermediate
overgroups. Sp\"ath expressed these requirements in the
language of block character triples in
\cite[Section 4]{Spaeth18Reduction}. For a simple group with
trivial Schur multiplier and cyclic outer automorphism group,
Brough--Ruhstorfer's criterion~\cite[Lemma 7.1]{BR22} reduces
the verification to an equivariant bijection for each block.
Ruhstorfer's verification for the remaining quasi-isolated
two-blocks of exceptional groups completed the
Alperin--McKay conjecture at the prime two~\cite{Ruh25}.
The present paper treats odd primes for the two families
in its title.

The ordinary character theory of the two families considered
here has been studied in detail. In 1987 Deriziotis--Michler computed
the character table and blocks of ${}^3D_4(q)$ and verified
the ordinary Alperin--McKay equality~\cite{DM87}.
An proved that equality for $G_2(q)$ in 1994~\cite{An94AM}
and studied Dade's conjecture for this family in 1996~\cite{An96}.
His later work treats invariant forms of the counting
conjectures and records the action of outer automorphisms on
ordinary character correspondences~\cite{An97,An07}.
For nondefining primes $\ell\geq5$, the 1997 invariant
calculation already supplies ordinary correspondences
for the noncyclic $G_2(q)$-blocks, retaining their
outer-automorphism stabilizers~\cite[\textup{(3C)(1)}]{An97}.
For the triality groups, An's proof of Dade's invariant
conjecture~\cite{An98} contains defect-preserving,
automorphism-equivariant correspondences for the noncyclic
abelian-defect blocks, as well as the height-zero characters
of the full-defect three-blocks. These are inputs to the
verification below.

Several general results supply the remaining ingredients.
Cabanes--Sp\"ath developed equivariant Jordan decomposition
and character extension methods for reductive groups with
connected centre~\cite{CS13}. Malle related characters of
blocks with abelian Sylow subgroups to characters of torus
normalizers~\cite{Malle14}. Kessar--Malle's results identify
the blocks containing constituents of Lusztig induction and
control the variation of the semisimple parameter within an
$\ell$-series~\cite{KM13,KM25}. Rossi's equivariant
parametrization of generalised Harish--Chandra series
\cite{Rossi25} gives the global parameters used here.
Schulte determined the relevant local structure and
automorphism actions in proving the inductive blockwise
Alperin weight condition for $G_2(q)$ and ${}^3D_4(q)$
\cite{Schulte16}. We use her structural and block-theoretic
results together with ordinary character correspondences.

\begin{theorem}\label{thm:main}
Let $q$ be a prime power. Let $S=G_2(q)$ with $q\geq3$,
or let $S={}^3D_4(q)$ with
$q\geq2$. Then $S$ satisfies the inductive Alperin--McKay
condition for every odd prime.
\end{theorem}

The verification separates the toral blocks from the
nonabelian-defect three-blocks. In type $G_2$, the two ordinary
character sets of a toral block are parametrized by the same
torus characters and relative Weyl-group characters. We
identify their individual blocks using maximal Brauer pairs,
prove that the parameters exhaust each block, and choose the
parametrizations simultaneously under automorphisms.
This includes the exceptional graph-field automorphism in
characteristic three. When $3\nmid q$, the principal three-block is the unique
block of maximal defect; Cabanes--Sp\"ath's equivariant McKay
theorem~\cite{CS26} and the cyclic-outer criterion apply to it.
The groups $G_2(3)$ and $G_2(4)$ use Breuer's verification for
their exceptional covering groups~\cite{Breuer}.

For ${}^3D_4(q)$, we use An's ordinary correspondences for
abelian-defect blocks. For each full-defect three-block we
compute the Sylow normalizer and match its nine height-zero
characters with An's global list. If $q=p^f$, the calculation
retains the complete outer group of order $3f$, including the
inner return of the chosen field representative in the
nonsplit torus model.

\section{The cyclic-outer criterion}\label{sec:criterion}

For a finite group $H$, write $\Irr(H)$ for its ordinary
irreducible characters and $\Irr_{\ell'}(H)$ for those
of degree prime to $\ell$. Write $\Bl(H)$ for its
$\ell$-blocks and $B_0(H)$ for its principal block;
$\Syl_\ell(H)$ is the set of Sylow $\ell$-subgroups of $H$.
The symbol $C_n$ denotes a cyclic group of order $n$,
and a subscript on an acting group denotes a stabilizer.
For $h\in H$, $\operatorname{Int}(h)$ is conjugation by $h$;
$\Inn(H)$ is the group of inner automorphisms and
$\Out(H)=\Aut(H)/\Inn(H)$.
Write $O_\ell(H)$ for the largest normal $\ell$-subgroup of $H$;
if $T$ is abelian, $O_{\ell'}(T)$ denotes its subgroup of
elements of order prime to $\ell$.
For $\chi\in\Irr(H)$, its defect is
$v_\ell(|H|)-v_\ell(\chi(1))$, where $v_\ell(n)$ is the
$\ell$-adic valuation of $n$.
For $a\in\Aut(H)$, put
$\chi^a(h)=\chi(a^{-1}(h))$. All induced character actions
use this convention.
Induction and inflation are denoted by $\Ind$ and $\Inf$,
with the groups specified whenever they are not determined
by the formula.
If $B$ is a block with defect group $D$, the relevant
automorphism group is
\[
                  \Gamma=\Aut(G)_{B,D}.
\]
Equivariance for a fixed $D$ is understood with respect to
this stabilizer. Equivalently, one may use the block stabilizer
on the conjugacy class of maximal Brauer pairs, transporting
the local group by inner conjugation.

We use the block-character-triple formulation of iAM in
\cite[Definition 4.12]{Spaeth18Reduction}.
In that formulation, a matched pair of characters must have
compatible projective representations with a common factor
set and matching centralizer scalars. The induced correspondences
must preserve block induction for every ordinary character
above the matched pair in each intermediate group.

\begin{proposition}[Brough--Ruhstorfer]\label{prop:cyclic}
Let $S$ be a nonabelian finite simple group with trivial
Schur multiplier and cyclic outer automorphism group.
Let $B$ be an $\ell$-block of $S$, with nontrivial defect
group $D$, and let $b$ be its Brauer correspondent in
$N_S(D)$. If there is an $\Aut(S)_{B,D}$-equivariant
bijection
\[
                  \Irr_0(B)\longrightarrow\Irr_0(b),
\]
then $B$ satisfies the inductive Alperin--McKay condition.
\end{proposition}

\begin{proof}
Apply \cite[Lemma 7.1(i)]{BR22}. Its ambient group is the
universal covering group; here this is $S$ itself.
The central-character requirement holds since $Z(S)=1$.
Moreover, $N_S(D)<S$: otherwise $D$ would be a nontrivial
normal $\ell$-subgroup of the nonabelian simple group $S$.
The lemma gives the block-character-triple condition, including
the ordinary characters above each matched pair.
\end{proof}

The cited lemma applies to an arbitrary prime $\ell$.

\begin{lemma}\label{lem:unique-full}
Let $S$ be as in Proposition~\ref{prop:cyclic}, and suppose
that $S$ has a unique $\ell$-block $B$ of maximal defect.
Then $B$ satisfies the inductive Alperin--McKay condition.
\end{lemma}

\begin{proof}
Let $P\in\Syl_\ell(S)$. A character of degree prime to
$\ell$ belongs to a block of maximal defect and has height
zero there. Hence $\Irr_{\ell'}(S)=\Irr_0(B)$.
Brauer's first main theorem gives a bijection between the
blocks of $S$ with defect group $P$ and the blocks of
$N_S(P)$ with that defect group. Consequently its Brauer
correspondent $b$ is the unique maximal-defect block of
$N_S(P)$, and
$\Irr_{\ell'}(N_S(P))=\Irr_0(b)$.
Cabanes--Sp\"ath's equivariant McKay theorem
\cite[Theorem B]{CS26} gives an
$\Aut(S)_P$-equivariant bijection between these two sets.
The uniqueness of $B$ also gives
$\Aut(S)_{B,P}=\Aut(S)_P$. Thus this bijection has the
block and equivariance properties in Proposition~\ref{prop:cyclic}.
\end{proof}

We also use the known iAM results in defining characteristic,
including exceptional covering groups
\cite[Lemma 7.4]{BR22}, and for cyclic-defect blocks at odd
primes~\cite[Theorem 1.1]{KS16Cyclic}. Blocks of central defect are excluded from the verification
in \cite[Definition 4.12]{Spaeth18Reduction}; for the
centreless groups below these are the defect-zero blocks.

\section{Toral ordinary parameters}\label{sec:toral-tools}

We use bold letters for algebraic groups over
$\overline{\mathbb F}_p$ and $F$ for a Frobenius endomorphism;
the corresponding finite group is the group of $F$-fixed
points. A superscript $*$ denotes a dual reductive group or
dual torus. The standard field Frobenius raising root
parameters to their $p^e$th powers is denoted by $F_{p^e}$.
If $\mathbf T$ is an $F$-stable maximal torus of
$\mathbf G$ and $T=\mathbf T^F$, then $R_T^G(\theta)$
denotes its Deligne--Lusztig virtual character for
$\theta\in\Irr(T)$. For any virtual character $V$, define
\[
       \Irr(V)=\{\chi\in\Irr(G):\langle V,\chi\rangle\ne0\}.
\]
Here $\langle V,\chi\rangle=|G|^{-1}
\sum_{g\in G}V(g)\overline{\chi(g)}$ is the ordinary
character inner product.
For semisimple $s\in\mathbf G^{*F}$, write
$\mathcal E(G,s)$ for the rational Lusztig series and
\[
 \mathcal E_\ell(G,s)=
 \bigcup_{t\in C_{\mathbf G^*}(s)^F\text{ an }\ell\text{-element}}
                 \mathcal E(G,st)
 \qquad(s\text{ of }\ell'\text{-order}).
\]
Jordan decomposition labels characters in $\mathcal E(G,s)$
by unipotent characters of $C_{\mathbf G^*}(s)^F$ when this
algebraic centralizer is connected.

A maximal Brauer pair $(D,b_D)$ for a block $B$ consists
of a defect group $D$ and a block $b_D$ of $C_G(D)$
associated with $B$. The maximal pairs of $B$ form one $G$-orbit.
We use the usual containment of Brauer pairs and Brauer's
first main theorem to identify corresponding blocks.

\begin{lemma}\label{lem:toral-local}
Suppose $T=A\times K$ is an abelian normal subgroup of
$N=T\rtimes W$, where $A$ is an $\ell$-group and $K$ is an
$\ell'$-group. Let $\lambda\in\Irr(K)$, inflated to $T$,
and put $E=W_\lambda$. Assume that $E$ is an $\ell'$-group
acting faithfully on $A$. Then $N$ has a unique block
$b$ covering the $N$-orbit of the torus block containing
$\lambda$. Its defect group is $A$.

Let $\mathcal H\leq\Aut(N)$ stabilize $T$ and $\lambda$,
and suppose that $\Lambda(\theta)$ extends each
$\theta\in\Irr(T)$ to $N_\theta$ with
$\Lambda(\theta^a)=\Lambda(\theta)^a$ for
$a\in\mathcal H\Inn(N)$.
Then the characters of $b$ are
\begin{equation}\label{eq:toral-local}
 \psi_{\nu,\eta}=
 \Ind_{N_{\lambda\nu}}^N
       \bigl(\Lambda(\lambda\nu)\Inf\eta\bigr),
 \qquad
 \nu\in\Irr(A)/E,\quad \eta\in\Irr(E_\nu).
\end{equation}
Here $\nu$ is inflated from $A$ to $T$,
$\Inf\eta$ is inflated through $N_{\lambda\nu}/T=E_\nu$,
and $\Irr(A)/E$ means a set of $E$-orbit representatives.
Changing a representative transports $\eta$ by the same
element of $E$. All these characters have height zero,
and the parametrization is $\mathcal H$-equivariant.
\end{lemma}

\begin{proof}
The inertia group of the torus block is
$I=T\rtimes E$, since its unique character of $\ell'$-order
is $\lambda$. The extension
$\widehat\lambda(te)=\lambda(t)$ allows us to remove
$\lambda$ by tensoring and then to factor out $K$.
The resulting group is $A\rtimes E$.
Every defect group contains the normal $\ell$-subgroup $A$;
since $A$ is Sylow, every block has defect group $A$.
Faithfulness gives $C_{A\rtimes E}(A)=A$.
This centralizer has a single block $b_0$, so $(A,b_0)$
is the unique maximal Brauer pair and there is one block. Fong--Reynolds correspondence
gives the assertion about $b$.

Clifford theory over $T$ gives exactly
\eqref{eq:toral-local}, with
\[
       \psi_{\nu,\eta}(1)=[W:E_\nu]\eta(1).
\]
Since $E_\nu$ is an $\ell'$-group, this degree has
$\ell$-part $|W|_\ell=|N:A|_\ell$.
Thus every character has height zero.
The equivariance follows by applying an automorphism to
induction and to the chosen extension map.
\end{proof}

\begin{lemma}\label{lem:torus-conjugacy}
Let $\mathbf C$ be a connected reductive group with Frobenius
$F$, and let $\mathbf T$ be an $F$-stable maximal torus such
that $F$ acts trivially on $N_{\mathbf C}(\mathbf T)/\mathbf T$.
If an $F$-stable connected closed algebraic subgroup $\mathbf J$ contains
$\mathbf T$, then every $\mathbf C^F$-conjugate of
$\mathbf T$ contained in $\mathbf J$ is
$\mathbf J^F$-conjugate to $\mathbf T$.
\end{lemma}

\begin{proof}
Write the other torus as $ {}^g\mathbf T$ with
$g\in\mathbf C^F$. Since maximal tori in the connected
group $\mathbf J$ are conjugate, choose $h\in\mathbf J$
with $ {}^h\mathbf T={}^g\mathbf T$.
Then $n=g^{-1}h\in N_{\mathbf C}(\mathbf T)$, and triviality
of the Weyl-group action gives
$h^{-1}F(h)=n^{-1}F(n)\in\mathbf T$.
Put $z=h^{-1}F(h)$. Lang's theorem on $\mathbf T$ supplies
$t\in\mathbf T$ with $tF(t)^{-1}=z$. Hence
$F(ht)=hzF(t)=ht$, and $ht\in\mathbf J^F$ has the
required conjugation action.
\end{proof}

\section{\texorpdfstring{The groups $G_2(q)$}{The groups G2(q)}}\label{sec:g2}

Throughout this section $q=p^f\geq5$ and $G=G_2(q)$.
The algebraic group of type $G_2$ has trivial centre and is
both simply connected and adjoint. The finite group $G$ is
simple, has trivial Schur multiplier, and has cyclic outer
automorphism group. In characteristic three its generator
is the exceptional graph-field automorphism $\gamma$ with
$\gamma^2=F_3$; its order on $G$ is $2f$.
These descriptions are recalled in \cite[Section 4.1]{Schulte16}.

\subsection{The blocks requiring a construction}

We may assume that $\ell\ne p$ is odd and that the defect
group of $B$ is noncyclic. Denote the $d$th cyclotomic
polynomial by $\Phi_d$. If $\ell\geq5$, the order
polynomial
\[
         q^6\Phi_1(q)^2\Phi_2(q)^2\Phi_3(q)\Phi_6(q)
\]
satisfies condition $(*)$ of \cite{Malle14}: exactly one
cyclotomic factor whose index is the order of $q$ modulo
$\ell$ contributes to its $\ell$-part.
Theorem 2.6 of that paper describes $B$ by a
central-defect $e$-cuspidal pair. A noncyclic defect group
must be the $\ell$-part of the full split or full
nonsplit torus:
\begin{equation}\label{eq:g2-torus}
 T=T_\epsilon\simeq C_{q-\epsilon}^2,\qquad
 A=O_\ell(T)\simeq C_{\ell^a}^2,\qquad
 \epsilon\in\{1,-1\},\quad
 \ell\mid q-\epsilon,\quad a=v_\ell(q-\epsilon).
\end{equation}
Indeed the $\Phi_3$ and $\Phi_6$ tori are cyclic,
and a proper Levi with nontrivial derived subgroup has
connected central rank one.
For $\ell=3$, Proposition 4.28 of \cite{Schulte16} says
that the principal block is the unique maximal-defect
block, all other blocks have abelian defect, and their
noncyclic defect groups are precisely of the form
\eqref{eq:g2-torus}. The root calculation in
Section~\ref{subsec:g2-anchor} proves, in every case under consideration,
\begin{equation}\label{eq:g2-normalizer}
          C_G(A)=T,\qquad N_G(A)=N_G(T).
\end{equation}
The principal three-block will be treated in
Section~\ref{subsec:g2-principal}.

Fix a maximal Brauer pair $(A,b_\lambda)$ of $B$.
The block $b_\lambda$ of $T$ has a unique character
$\lambda$ of $\ell'$-order. Put $K=O_{\ell'}(T)$.
Let $(\mathbf T^*,s)$ be dual to $(\mathbf T,\lambda)$,
where $s$ is an $\ell'$-element of the dual torus.
Put $T^*=(\mathbf T^*)^F$ and $A^*=O_\ell(T^*)$;
torus duality identifies $A^*$ with $\Irr(A)$.

\subsection{The local ordinary characters}

The torus normalizer admits an actual splitting
\[
 N:=N_G(T)=T\rtimes W,\qquad
 W\simeq S_3\times C_2\simeq D_{12}.
\]
Here $D_{12}$ denotes the dihedral group of order twelve.
One model uses the long-root $\SL_3$ subgroup:
let $P_\pi$ be the permutation matrix of $\pi\in S_3$ and
put $c(\pi)=\operatorname{sgn}(\pi)P_\pi$.
Then $c(\pi)c(\rho)=c(\pi\rho)$ and
$\det c(\pi)=\operatorname{sgn}(\pi)^4=1$.
The inverse-transpose involution $v$ fixes every $c(\pi)$.
The permutation subgroup intersects the diagonal torus
trivially, and the Weyl action of $v$ is inversion.
Thus $W=c(S_3)\times\langle v\rangle$ is a complement.
The construction is valid for both the Frobenius $F_q$
and the twisted Frobenius $\operatorname{Int}(v)F_q$,
and ordinary field maps fix the displayed complement.
Compare \cite[Lemma 4.4 and Section 4.2.2]{Schulte16}.

Set $E=W_\lambda$. This is an $\ell'$-group:
for $\ell\geq5$ this follows from $|W|=12$, and
at three it is the inertial quotient
$N_G(A,b_\lambda)/(A C_G(A))=N_G(A,b_\lambda)/T$
of the maximal abelian Brauer pair, hence has order prime to three. Its action on $A$ is faithful.
Indeed the rank-two torus action is generated by
\[
 r=\begin{pmatrix}-1&-1\\1&0\end{pmatrix},\qquad
 u=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad -I.
\]
The twelve resulting matrices have entries in
$\{0,1,-1\}$ and remain distinct modulo every odd prime.

For ordinary field actions the complement gives an
equivariant extension map for all $\theta\in\Irr(T)$
by assigning value one on $W_\theta$.
This extension is also compatible with conjugation by $T$:
for $t\in T$ and $w\in W_\theta$,
$\theta(t^{-1}w(t))=\theta(t)^{-1}\theta(w(t))=1$.
Conjugation by $W$ transports the same formula, giving
equivariance under $\Inn(N)$.
When $p=3$, use the extension map of
\cite[Lemma 3.1]{Johansson23}, transported from its rational
torus model by Lang--Steinberg conjugacy.
It is defined on all torus characters and is equivariant
under the graph-field normalizer. Its parameter is
$e=1$ or $2$ here. The hypotheses $f\geq2$ and $\ell\geq5$
hold because $q\geq5$ and $\ell\ne p=3$ is odd.

Lemma~\ref{lem:toral-local} therefore parametrizes the
entire ordinary character set of a single block $b$ of $N$
by
\begin{equation}\label{eq:g2-local}
 \psi_{\nu,\eta}=
 \Ind_{N_{\lambda\nu}}^N
       \bigl(\Lambda(\lambda\nu)\Inf\eta\bigr),
 \qquad
 \nu\in\Irr(A)/E,\quad \eta\in\Irr(E_\nu).
\end{equation}
The maximal pair of $b$ is the pair fixed above, so $b$
is the Brauer correspondent of $B$ in the actual
normalizer $N_G(A)$.

\subsection{Block membership}\label{subsec:g2-anchor}

Use torus coordinates $h(z_1,z_2,z_3)$ with
$z_1z_2z_3=1$. The short-root values are $z_i^{\pm1}$, and the long-root
values are $z_i/z_j$ for $i\ne j$.
For $\zeta$ of order $\ell^a$ take
\[
 a_1=h(\zeta,\zeta^{-1},1),\qquad
 a_2=h(\zeta,1,\zeta^{-1}).
\]
The short-root values on $a_1$ are
$\zeta,\zeta^{-1},1$ and their inverses; the long-root
values are $\zeta^{\pm1},\zeta^{\pm2}$.
Thus only the pair indexed by $z_3$ centralizes $a_1$,
and it has values $\zeta^{\pm1}$ on $a_2$.
Consequently
\[
 C_{\mathbf G}^{\circ}(a_1,a_2)=\mathbf T.
\]
This also holds when $\ell=3$ and $a=1$.
Since $a_1,a_2$ generate $A$, every element of $N_G(A)$
normalizes $\mathbf T$. The faithful Weyl action on $A$
therefore gives $C_G(A)=T$. As $A=O_\ell(T)$ is
characteristic in $T$, we obtain
\[
 N_G(A)=N_G(\mathbf T)=N_G(T),
\]
which proves \eqref{eq:g2-normalizer}.
For the generator chain $a_1,a_2$,
\cite[Proposition 2.16(1)]{KM13} gives the nonvanishing
Lusztig-restriction pairings required in Proposition 2.12
of that paper, since the source Levi is a torus.
The terminal group is $\mathbf T$, so Proposition 2.13(1)
gives the terminal single-block condition.
Proposition 2.12 therefore places every constituent of
$R_T^G(\lambda)$ in the block with Brauer pair
$(A,b_\lambda)$, namely $B$.

Let $t\in A^*$ be dual to $\nu\in\Irr(A)$.
Both $C_{\mathbf G^*}(s)$ and
$C_{\mathbf G^*}(st)$ are connected, since
$\mathbf G^*$ is simply connected.
Frobenius acts trivially on the Weyl group of the full
split or full nonsplit torus: the two torus types
correspond to the central Weyl elements $1$ and $-1$.
Lemma~\ref{lem:torus-conjugacy}, applied with ambient
group $\mathbf G^*$ and subgroup $C_{\mathbf G^*}(st)$,
therefore verifies the rational-conjugacy hypothesis
of \cite[Lemma 2.8]{KM25}.
Jordan decomposition identifies constituents of
$R_T^G(\lambda\nu)$ with the unipotent torus series in
$C_{\mathbf G^*}(st)^F$. That lemma now places every such
constituent in the same block as a constituent of
$R_T^G(\lambda)$, hence in $B$.

\subsection{Parametrization and exhaustion}

Put $e=e_\ell(q)$, the multiplicative order of $q$ modulo
$\ell$. Thus $e=1$ for $\epsilon=1$ and $e=2$ for
$\epsilon=-1$. An $e$-split Levi subgroup is the centralizer
of a torus whose order polynomial is a power of $\Phi_e$.
Here $\mathbf T$ is itself such a torus and is its own
centralizer. It has no proper Levi subgroup, so every
$(\mathbf T,\theta)$ is an $e$-cuspidal pair.
Its relative Weyl group is
$N_G(T,\theta)/T$; for $\theta=\lambda\nu$ this is $E_\nu$.

The equivariant Jordan decomposition and relative-group
identifications of \cite[Theorem 3.2 and Corollary 3.3]{Rossi25},
together with its Theorem 3.4 and Lemmas 3.5--3.6, give
bijections
\begin{equation}\label{eq:g2-global}
 I_{T,\lambda\nu}:\Irr(E_\nu)
             \longrightarrow \Irr(R_T^G(\lambda\nu)).
\end{equation}
The algebraic group $\mathbf G$ has connected centre,
and its derived group has type $G_2$, as required in
\cite[Hypothesis 3.1]{Rossi25}.
The automorphism group used there consists of restrictions
of bijective algebraic morphisms commuting with $F$;
it includes the exceptional graph-field morphism in
characteristic three. The stated results apply at $\ell=3$
as well. The maps will be chosen simultaneously in
Section~\ref{subsec:g2-equivariance}.

The packets indexed by $\Irr(A)/E$ are distinct.
If $st$ and $st'$ are
rationally conjugate, their $\ell'$-parts show that a
conjugator centralizes $s$. The two copies of
$\mathbf T^*$ in $C_{\mathbf G^*}(st')$ can be
identified by a rational element of that centralizer,
by Lemma~\ref{lem:torus-conjugacy}.
Correcting the conjugator by this element puts it in
the normalizer of the marked pair $(\mathbf T^*,s)$.
Thus $t$ and $t'$ differ precisely by the action of $E$.
For a fixed $t$ the actual relative group is $E_\nu$,
as in the local formula. Rossi's relative-group
identification is equivariant for this action.

For $\ell\geq5$, \cite[Theorem 2.9 and Proposition 2.7(c)]{Malle14}
give
\[
                |\Irr(B)|=|\Irr(A\rtimes E)|.
\]
Its extension hypothesis holds by the local
construction above. The disjoint packets
\eqref{eq:g2-global} already lie in $B$, and their
total size is the right-hand side by Clifford theory.
They therefore exhaust $\Irr(B)$.

For $\ell=3$, since $E$ is a $3'$-group,
$\lambda\ne1$: otherwise $E=W$, whose order is divisible
by three. Hence $s\ne1$.
By \cite[Theorem 2.3(a)]{KM13}, $\mathcal E_3(G,s)$ is
a union of blocks. The already anchored series
$R_T^G(\lambda)$ has a constituent in $B$, so
$\Irr(B)\subseteq\mathcal E_3(G,s)$.
The connected centralizer of this nonidentity
$3'$-element has root type
\[
                    T,\qquad A_1T,\qquad A_1^2.
\]
Indeed the long-root $A_2$ centralizer would require
$z_1=z_2=z_3$ and $z_1^3=1$, giving a parameter of
order three; the full $G_2$ centralizer would force
$s=1$. The root conditions $z_i=1$ and $z_i=z_j$
leave only the proper closed root systems $A_1$ and
$A_1^2$ in the other non-toral cases.

Frobenius acts on the root subsystem by $1$ or $-1$,
so it preserves each $A_1$ component. For each such component,
\[
       |\SL_2(q)|_3=(q-\epsilon)_3,
\]
since $3$ divides exactly one of $q-1$ and $q+1$.
The central isogenies in these rank-one products have
two-power kernels, which do not alter the three-part.
Together with the central torus this gives
\[
       |C_{\mathbf G^*}(s)^F|_3=(q-\epsilon)_3^2=|A^*|.
\]
Thus $A^*$ is a Sylow three-subgroup of this centralizer. Start with any ordinary character in
$\mathcal E_3(G,s)$ and conjugate the three-part of its
semisimple label into $A^*$.
Since $s$ is a power of $st$, the centralizer of $st$
is a connected subgroup of $C_{\mathbf G^*}(s)$
containing $\mathbf T^*$, again
with only rank-one root components.
Every unipotent character of such a centralizer belongs
to its full $\epsilon$-torus series: for a rank-one factor the two virtual characters from
the split and nonsplit tori are $1+\mathrm{St}$ and
$1-\mathrm{St}$, respectively, where $\mathrm{St}$ denotes
the Steinberg character; for two factors one
takes their products.
The Jordan inverse thus places the arbitrary character
in one of the packets \eqref{eq:g2-global}.
The block anchor already proved that all these packets
lie in $B$. This proves exhaustion at three, including
all nonunipotent ordinary characters in the block.

\subsection{Degrees and the full automorphism action}
\label{subsec:g2-equivariance}

Write $\chi_{\nu,\eta}=I_{T,\lambda\nu}(\eta)$.
The degree formula in \cite[Lemma 3.6]{Rossi25} gives
\[
 \chi_{\nu,\eta}(1)_\ell
       =|G:N_G(T,\lambda\nu)|_\ell\,\eta(1)_\ell
       =|G:T|_\ell.
\]
Since $|T:A|$ is prime to $\ell$, this is $|G:A|_\ell$.
The local degree in \eqref{eq:g2-local} has
$\ell$-part $|N:A|_\ell$.
Thus all the characters just parametrized have height
zero in their respective blocks, and
\begin{equation}\label{eq:g2-bijection}
          \chi_{\nu,\eta}\longmapsto\psi_{\nu,\eta}
\end{equation}
is a bijection $\Irr_0(B)\longrightarrow\Irr_0(b)$.

We now make the simultaneous choice of the global maps.
Set $\Gamma=\Aut(G)_{B,A}$ and $H=\Gamma_{b_\lambda}$.
An automorphism stabilizing $A$ also stabilizes
$T=C_G(A)$, and $H$ fixes $\lambda$, the unique character
of $\ell'$-order in $b_\lambda$.
The maximal Brauer pairs of $B$ with first component $A$
form one $N$-orbit. Therefore
\begin{equation}\label{eq:g2-frattini}
             \Gamma=\Inn(N)H.
\end{equation}
Here $\Inn(N)$ denotes the automorphisms of $G$ induced
by elements of $N$.

Let $\Theta=\{\lambda\nu:\nu\in\Irr(A)\}$.
For one $\theta$ in each $H$-orbit on $\Theta$, choose
the $H_\theta$-equivariant map supplied by
\cite[Lemma 3.5]{Rossi25}. If $h\in H$, define the map
at $\theta^h$ by
\[
             I_{T,\theta^h}(\eta^h)
                    =I_{T,\theta}(\eta)^h.
\]
Two choices of $h$ differ by an element of $H_\theta$;
the stabilizer equivariance makes this definition
independent of that choice. Rossi's relative-group
isomorphism transports $\eta$ by the conjugation action
on $N_\theta/T$.

First use all pairs $(\nu,\eta)$ with
$\nu\in\Irr(A)$ and $\eta\in\Irr(E_\nu)$.
The group $H$ contains the automorphisms induced by
$N_\lambda$, so the transported global maps respect the
$E=N_\lambda/T$-identifications on these pairs.
The equivariant extension map gives the same
identifications in the local Clifford parametrization.
Consequently \eqref{eq:g2-bijection} is an
$H$-equivariant bijection on the quotient parameter set.
Conjugation by $N$ acts trivially on both $\Irr(G)$ and
$\Irr(N)$; \eqref{eq:g2-frattini} proves
$\Gamma$-equivariance.
In the nonsplit model an ordinary field representative
may satisfy $F_p^f=\operatorname{Int}(v)$; this actual
return is retained by the complement construction.
When $p=3$, the whole graph-field group is retained by
Johansson's extension map.
Proposition~\ref{prop:cyclic} proves iAM for every
noncyclic abelian-defect block considered here.

\subsection{The principal three-block and small groups}
\label{subsec:g2-principal}

If $3\nmid q$, \cite[Proposition 4.28(i)]{Schulte16}
states that the principal three-block of $G$ is its
unique maximal-defect three-block.
Lemma~\ref{lem:unique-full} proves iAM for this block.

The defining-characteristic and cyclic-defect cases
were already covered in Section~\ref{sec:criterion}.
For $q=3,4$, the universal covering groups have
exceptional multipliers. We use the computations
recorded in \cite{Breuer}: both $G_2(3)$ and $G_2(4)$
are explicitly listed for the inductive Alperin--McKay
condition, with all required Schur covers and prime
divisors. This supplies the two exceptional-cover cases.
This completes the $G_2$ part of
Theorem~\ref{thm:main}.

\section{The triality groups}\label{sec:triality}

\begin{theorem}\label{thm:triality}
For every prime power $q$, the simple group ${}^3D_4(q)$ satisfies
the inductive Alperin--McKay condition at every odd prime.
\end{theorem}

Write $G={}^3D_4(q)$, where $q=p^f$.  This group is centreless and
is its own universal covering group, including when $q=2$.
Moreover $\Out(G)$ is cyclic of order $3f$; the usual field
automorphism represents a generator
\cite[Section~5.1 and Proposition~5.4]{Schulte16}.
Consequently, by \cite[Lemma~7.1(i)]{BR22}, it suffices to construct,
for each block $B$ with defect group $D$, an
$\Aut(G)_{B,D}$-equivariant bijection
\[
       \Irr_0(B)\longrightarrow\Irr_0(b),
       \qquad b\in\Bl(N_G(D)),\quad b^G=B.
\]
The central-character condition is automatic.  This cited criterion
supplies the required block character-triple condition.
The central-defect convention was recalled in
Section~\ref{sec:criterion}.
The prime $p$ is covered by \cite[Lemma~7.4]{BR22}, and nontrivial
cyclic-defect blocks at odd primes by
\cite[Theorem~1.1]{KS16Cyclic}.

\subsection{Blocks with abelian defect}

An constructs his maps using the full outer generator $\alpha$ of
order $3f$, as specified in \cite[\textup{(2.1)}]{An98}.
Here and below the numbered parts of \textup{(3C)} refer to the
author's report linked in the bibliography.

\begin{lemma}\label{lem:triality-abelian-map}
Let $\ell\ne p$ be odd, and suppose that $B$ has noncyclic abelian
defect group $D$.  There is an
$\Aut(G)_{B,D}$-equivariant, defect-preserving bijection
$\Irr(B)\longrightarrow\Irr(b)$ for its Brauer correspondent $b$.
\end{lemma}
\begin{proof}
For $\ell\ge5$, the noncyclic defect groups are the $\ell$-parts of
the tori
\[
 T_\epsilon\simeq C_{q^3-\epsilon}\times C_{q-\epsilon},
 \qquad
 T_{2,\epsilon}\simeq C_{q^2+\epsilon q+1}^{\,2},
 \qquad \epsilon\in\{1,-1\}.
\]
Their centralizers are the indicated tori, and their normalizers
are the corresponding torus normalizers.  The same two forms
describe the noncyclic abelian three-defect groups
\cite[Section~2 and \textup{(3C)}]{An98}; see also
\cite[Proposition~5.26]{Schulte16}.

For $\ell\ge5$, and also for $\ell=3$ with $D=O_3(T_{2,\epsilon})$,
the map in \cite[\textup{(3C)(3)}, equations \textup{(3.5)--(3.6)}]{An98}
has domain $\Irr(b)$ with $b$ the block of $N_G(D)$ inducing $B$.
It is a bijection on the whole ordinary block, preserves defects,
and commutes with the outer generator.  For $\ell=3$ and
$D=O_3(T_\epsilon)$, use the map called $\Psi_2$ in
\cite[\textup{(3C)(4)}]{An98}.  Its domain is again the block of
$N_G(D)=N_G(T_\epsilon)$.

The formulas use a semisimple torus label and an ordinary
coefficient in its inertia quotient.  They commute with the
normalizer action and with every power of $\alpha$ that carries the
chosen block to itself.  Inner automorphisms of $N_G(D)$ act
trivially on its irreducible characters.  The Frattini argument,
applied to the block and a maximal Brauer pair, therefore gives
equivariance for the full stabilizer $\Aut(G)_{B,D}$.
Restricting the defect-preserving correspondence to height zero
gives the required Alperin--McKay bijection.
\end{proof}

In these correspondences the semisimple label is paired
with a unipotent label in its centralizer. A toral centralizer
contributes one label; a rank-one centralizer contributes
$1$ and the Steinberg character; a centralizer of type
$A_2^\epsilon$ contributes the labels of degrees
$1,q(q+\epsilon),q^3$. Here $A_2^1$ and $A_2^{-1}$ denote
the split and unitary types, respectively. An's formulas also specify the
four product labels for an involution centralizer and
the unipotent labels at the identity. The block membership
is part of \cite[\textup{(3C)(3)--(4)}]{An98}.

\subsection{The normalizer of a Sylow three-subgroup}

It remains to consider $\ell=3\ne p$ and nonabelian defect.
The block classification shows that such a defect group is a
Sylow three-subgroup \cite[\textup{(3C)}]{An98}.
Choose $\epsilon\in\{1,-1\}$ with $q\equiv\epsilon\pmod3$, and set
\[
 a=v_3(q-\epsilon),\qquad
 m=q^2+\epsilon q+1=3c,
 \qquad (c,6)=1.
\]
In $T=T_\epsilon$, put
\[
 A=O_3(T)\simeq C_{3^{a+1}}\times C_{3^a}.
\]
Write $N_{\rm alg}(T)=N_{\mathbf G}(\mathbf T)^F$ for the
rational points of the algebraic torus normalizer.
The root construction below first gives
\[
 N_{\rm alg}(T)=T\rtimes K,\qquad
 K=\langle\sigma,\tau\rangle\times\langle\iota\rangle
       \simeq S_3\times C_2.
\]
Take the simply connected algebraic group $\mathbf G$
of type $D_4$ with simple roots $r_1,r_2,r_3,r_4$,
where $r_2$ is the central node. Pinned triality $\rho$
cycles $r_1,r_3,r_4$ and fixes $r_2$.
Write $h_i=h_{r_i}(-1)$ and $n_i=n_{r_i}(1)$ for the
Chevalley torus elements and root representatives.
Put $r_{12}=r_1+2r_2+r_3+r_4$, $n_{12}=n_{r_{12}}(1)$, and
$n_0=n_1n_3n_4n_{12}$.
The representatives for the two tori are
\[
 u=h_1h_3h_4n_2,\qquad v=h_2n_1n_3n_4,\qquad
 \sigma=(uv)^2,\quad \tau=u,\quad \iota=(uv)^3.
\]
Lemma~\ref{lem:rootlifts} proves
$u^2=v^2=1$, $(uv)^6=1$ and $(uv)^3=n_0$.
The images of $u,v$ generate the triality-fixed Weyl group
of order twelve, so they give a complement.
All representatives are fixed by the prime-field map and
by $\rho$. They are rational for both
$\rho F_q$ and $\operatorname{Int}(n_0)\rho F_q$.
These are tori~1 and~7 in \cite[Table 3]{GS23}; their
normalizers also occur in \cite[\textup{(2.6)}]{An98}.

Set $Q=\epsilon q$. In coroot coordinates the finite torus
consists of
\begin{equation}\label{eq:triality-whole-torus}
 (t_1,t_2,t_1^Q,t_1^{Q^2}),\qquad
 t_1^{Q^3-1}=t_2^{Q-1}=1.
\end{equation}
Negative exponents have their usual multiplicative meaning.
The root reflections act by
\[
 u(t_1,t_2)=(t_1,t_1^m/t_2),\qquad
 v(t_1,t_2)=(t_2/t_1,t_2),\qquad m=Q^2+Q+1.
\]
Using $m\equiv3\pmod{Q-1}$ and
$m(m-3)=(Q^3-1)(Q+2)$ gives
\begin{equation}\label{eq:triality-sigma-whole}
 \sigma(t_1,t_2)=(t_1^{1-m}t_2,t_1^{-m}t_2).
\end{equation}
Also $\tau=u$ and $\iota=n_0$ acts by inversion.

The action on the unequal cyclic coordinates
$x\in\mathbb Z/3^{a+1}\mathbb Z$ and
$y\in\mathbb Z/3^a\mathbb Z$ is
\begin{equation}\label{eq:triality-action}
 \sigma(x,y)=(-2x+3y,-x+y),\qquad
 \tau(x,y)=(x,x-y),\qquad
 \iota(x,y)=(-x,-y).
\end{equation}
To obtain these formulas from
\eqref{eq:triality-whole-torus}--\eqref{eq:triality-sigma-whole},
put $t_1=\zeta^x$, $t_2=\zeta^{3y}$ with
$|\zeta|=3^{a+1}$. If $q-\epsilon=3^a d$, then
\[
 \frac m3=1+\epsilon3^a d+3^{2a-1}d^2
          \equiv1\pmod{3^a}.
\]
Thus $m\equiv3\pmod{3^{a+1}}$ and
\eqref{eq:triality-action} follows.
The equations $\sigma(x,y)=(x,y)$ give $x\equiv0\pmod{3^a}$
and $y=0$. The image of $\sigma-1$ is generated by
$(-3,-1)$ and $(3,0)$. Hence
\begin{equation}\label{eq:triality-fixed-commutator}
 C_A(\sigma)=\{(3^aj,0):j\in\mathbb F_3\},\qquad
 [A,\sigma]=3\mathbb Z/3^{a+1}\mathbb Z
                  \times\mathbb Z/3^a\mathbb Z.
\end{equation}
The action of $\sigma$ has order three, and $\tau$ is an
involution conjugating it to its inverse; together their
image is $S_3$. They both fix $x$ modulo three, whereas
$\iota$ negates it. Therefore $\iota$ is outside that image,
and $K$ acts faithfully on $A$.

Put $S=A\rtimes\langle\sigma\rangle$.  The order of $G$ gives
$|S|=3^{2a+2}=|G|_3$.  If an abelian subgroup $U\leq S$ is not contained in $A$,
choose an element of $U\setminus A$. It acts on $A$ by
$\sigma$ or $\sigma^2$, so $U\cap A\leq C_A(\sigma)$.
Also $U/(U\cap A)$ embeds in $S/A\simeq C_3$.
Thus $|U|\leq9$.  Since $|A|\ge27$, $A$ is the unique
abelian subgroup of its order and is characteristic in $S$.
For a root $r=\sum_i b_i r_i$, restriction to $A$ has
dual coordinates
\[
 \bigl(2b_1-mb_2+2Qb_3+2Q^2b_4,\,
            -b_1+2b_2-b_3-b_4\bigr)
\]
modulo $3^{a+1}$ and $3^a$, respectively.
Modulo three, the invertible target change
$(x,y)\mapsto(2x,x+2y)$ changes this map into
\[
 \begin{pmatrix}1&0&1&1\\0&1&0&0\end{pmatrix}.
\]
For the twelve positive roots, listed in
Appendix~\ref{sec:rootlifts}, the images are
\[
\begin{gathered}
(1,0),(0,1),(1,0),(1,0),(1,1),(1,1),\\
(1,1),(2,1),(2,1),(2,1),(0,1),(0,2).
\end{gathered}
\]
All are nonzero; the negative roots have their negatives.
Thus no root centralizes $A$, and
$C_{\mathbf G}^{\circ}(A)=\mathbf T$.
Every element of $N_G(A)$ normalizes this identity component,
so $N_G(A)\leq N_{\rm alg}(T)$.
The faithful action of $K$ on $A$ then gives $C_G(A)=T$.
Since $A=O_3(T)$ is characteristic in the finite torus $T$,
\[
 N_G(T)\leq N_G(A)\leq N_{\rm alg}(T)\leq N_G(T).
\]
Thus the algebraic and finite torus normalizers coincide,
including at $q=2$. The characteristic property of $A$ in $S$
now puts $N_G(S)$ in this group.

The fixed-point equations in
\eqref{eq:triality-sigma-whole} give
$t_1^m=1$ and $t_2=1$. Hence
\[
 C_T(\sigma)=\{(t_1,1):t_1^m=1\}\simeq C_m.
\]
Since $C_G(A)=T$, this is also $C_G(S)$, in agreement
with \cite[Proposition~5.19(ii)]{Schulte16}.
Set $C=O_{3'}(C_T(\sigma))\simeq C_c$.
An element of $T$ normalizes $S$ precisely when its
$\sigma$-commutator belongs to $A$, equivalently when its
$3'$-part belongs to $C$.  Therefore
\begin{equation}\label{eq:triality-actual-normalizer}
 N:=N_G(S)=(A\times C)\rtimes K,
 \qquad C_G(S)=C_A(\sigma)\times C.
\end{equation}
On $C_T(\sigma)$, the element $u$ fixes $t_1$ and $v$
replaces it by $t_1^{-1}$. Thus
$S_3=\langle\sigma,u\rangle$ fixes $C$, and
$\iota=(uv)^3$ inverts it.
For $q=2$, these formulas give $|S|=81$ and $c=1$.

\subsection{Nine characters in each full-defect block}

The $N_G(S)$-conjugacy classes of maximal Brauer pairs with
first component $S$ are indexed by $\lambda\in\Irr(C)$ up to inversion.  Write $B_{[\lambda]}$ for
the corresponding block of $G$ and $b_{[\lambda]}$ for its Brauer
correspondent in $N$.  The principal block corresponds to
$\lambda=1$.

The inertia subgroup of $\lambda$ in $N$ is
$(A\times C)\rtimes K_\lambda$, where $K_\lambda=K$ for
$\lambda=1$, and $K_\lambda=S_3$ otherwise.
The character $\lambda$ extends to this subgroup by being trivial on
$A$ and $K_\lambda$.  Tensoring by its inverse and then factoring
out $C$ identifies its covering characters with
$\Irr(A\rtimes K_\lambda)$.
This latter group has a single three-block. Indeed every
defect group contains the normal three-subgroup $A$, so
each block idempotent has nonzero Brauer image at $A$.
Faithfulness gives $C_{A\rtimes K_\lambda}(A)=A$.
The group algebra of $A$ over a field of characteristic
three is local and has a single nonzero central idempotent.
The Brauer images of distinct block idempotents are
orthogonal, so there is exactly one block.
Fong--Reynolds correspondence gives one block of $N$
above $[\lambda]$. Its maximal Brauer pair is
$(S,b_\lambda)$, with $b_\lambda$ the block of
$C_G(S)=C_3\times C$ labelled by $\lambda$; hence it
is $b_{[\lambda]}$.

By \eqref{eq:triality-fixed-commutator}, the $\sigma$-invariant
characters of $A$ are exactly
\[
       \nu_j(x,y)=\exp(2\pi i jx/3),\qquad j\in\mathbb F_3.
\]
For a local irreducible character to have degree prime to three,
its $A$-constituent must be one of these three characters.
The element $\tau$ fixes all three and $\iota$ sends $j$ to $-j$.
For $(\lambda,j)\ne(1,0)$, the local parameters are thus
\begin{equation}\label{eq:triality-three-labels}
 (\lambda,j,\eta),\qquad \eta\in\Irr(S_3),\qquad
 (\lambda,j,\eta)\sim(\lambda^{-1},-j,\eta).
\end{equation}
Extend $\lambda\nu_j$ trivially over $S_3$, writing the
extension as $\widehat{\lambda\nu_j}$. The corresponding
character is
\[
 \psi_{\lambda,j,\eta}=
 \Ind_{(A\times C)\rtimes S_3}^{N}
 \bigl(\widehat{\lambda\nu_j}\,\Inf\eta\bigr),
\]
where $\eta$ is inflated through the quotient by $A\times C$.
Its degree is $2\eta(1)$.
At $(\lambda,j)=(1,0)$ use instead the six inflated characters
of $K\simeq D_{12}$.
Clifford restriction to $A\times C$ recovers the parameters, so
this list is both injective and exhaustive.
It gives nine height-zero characters in each $b_{[\lambda]}$.

Let $T^*=(\mathbf T^*)^F$ be the finite torus dual to $T$,
with the dual Weyl action. Choose $\omega$ of order
$q^3-\epsilon=m(q-\epsilon)$ and write
$t_1=\omega^X$, $t_2=\omega^{mY}$, where $X$ is taken
modulo $q^3-\epsilon$ and $Y$ modulo $q-\epsilon$.
Equation~\eqref{eq:triality-sigma-whole} gives
\[
 \sigma(X,Y)=((1-m)X+mY,-X+Y).
\]
Thus the image of $\sigma-1$ is generated by
$(-m,-1)$ and $(m,0)$, equivalently by $(m,0)$ and $(0,1)$.
The quotient is cyclic of order $m$, with coordinate $X$ modulo $m$.
Torus duality therefore gives
\[
 C_{T^*}(\sigma)\simeq\Irr(T/[T,\sigma])\simeq C_m.
\]
Use the scalar correspondence in
\cite[\textup{(3.1)} and \textup{(3C)(9)}]{An98} to choose
the $3'$-element $s_\lambda\in C_{T^*}(\sigma)$ whose
associated linear character on $C$ is $\lambda$.
This is the correspondence used for the individual blocks,
and it commutes with the field action and inversion.
Choose a generator $z$ of $O_3(C_{T^*}(\sigma))$;
its powers are labelled by $j\in\mathbb F_3$.
The individual block descriptions in
\cite[\textup{(3C)(6),(9)}]{An98} give, for
$(\lambda,j)\ne(1,0)$, the three characters with semisimple label
$s_\lambda z^j$ and unipotent labels of degrees
\[
                      1,\quad q(q+\epsilon),\quad q^3.
\]
Their centralizer is of type $A_2^\epsilon$ with its central torus.
The rational fusion is precisely
$(s_\lambda,z^j)\sim(s_\lambda^{-1},z^{-j})$.
Pair the trivial, sign and degree-two characters of $S_3$ with
$1$, the Steinberg character, and the middle unipotent character,
respectively.

For $\lambda\ne1$, the group $H_\epsilon$ used in
\cite[\textup{(3C)(9)}]{An98} has the form
\[
 H_\epsilon=C\times H_0,\qquad
 H_0\simeq\SL_3^\epsilon(q)\mathbin{\cdot}3.
\]
Here $\SL_3^+(q)=\SL_3(q)$ and $\SL_3^-(q)=\SU_3(q)$.
The block used there is $B_0(H_0)\otimes\lambda$, with
$S\in\Syl_3(H_0)$ and
$C_{H_\epsilon}(S)=C_G(S)=C_3\times C$.
The centralizer of $S$ in $H_0$ is $C_3$.
The maximal Brauer pair of its principal block uses the
principal block of $C_3$, which is its unique block.
Consequently $B_0(H_0)\otimes\lambda$ has maximal pair
$(S,b_\lambda)$ in $H_\epsilon$.
The block induction to $G$ in An's construction preserves
this pair. Uniqueness of the block containing the pair
identifies that induced block with $B_{[\lambda]}$.

At $(1,0)$, the principal block has six unipotent characters of
degree prime to three.  Together with the three characters at
$z\ne1$, these are exactly $\Irr_0(B_{[1]})$
\cite[\textup{(3C)(6)}, equation~\textup{(3.7)}]{An98}.
An also shows there that all nine height-zero characters
of the principal block are fixed by the full outer generator.
Pair the six unipotent characters with the six characters
of $K$ in any fixed order.
The preceding descriptions give a bijection
\[
 \Omega_{[\lambda]}:\Irr_0(B_{[\lambda]})
                      \longrightarrow\Irr_0(b_{[\lambda]}).
\]

\subsection{The entire outer action}

The prime-field root representatives defining $K$ are fixed by
the prime-field map $a_0=F_p$. With the character convention
of Section~\ref{sec:criterion}, its action in the rational
torus models on both sets of parameters is
\[
       (\lambda,j,\eta)\longmapsto
       (\lambda^{p^{-1}},p^{-1}j,\eta).
\]
Here the inverse exponents are taken modulo $c$ and modulo
three, respectively. The three $A_2^\epsilon$ unipotent labels
are distinguished by their degrees and hence are fixed, including
after a correcting inverse-transpose automorphism.  At $(1,0)$,
the six local characters and their six global partners are fixed.
For the global action one may also use
\cite[\textup{(3.1)--(3.3)}]{An98}.

Recall $n_0=(uv)^3$ from Lemma~\ref{lem:rootlifts}.
It has order two, is fixed by $\rho$ and $F_p$, and
centralizes $K$.
The two rational models have Frobenius
\[
 F_+=\rho F_q,\qquad F_-=\operatorname{Int}(n_0)\rho F_q.
\]
Thus the prime-field representative $a_0=F_p$ satisfies
\[
 a_0^{3f}=1\quad(\epsilon=1),\qquad
 a_0^{3f}=\operatorname{Int}(n_0)\quad(\epsilon=-1).
\]
Its outer image is the full generator of order $3f$.
For the nonsplit model, Lang's theorem gives $h\in\mathbf G$
with $F_+(h)=hn_0$. Conjugation by $h$ identifies
$\mathbf G^{F_-}$ with $\mathbf G^{F_+}$ and transports
$F_p$ to $\operatorname{Int}(hF_p(h)^{-1})F_p$.
Since $n_0$ is fixed by $F_p$, we have
$F_+(hF_p(h)^{-1})=hF_p(h)^{-1}$.
The transported map thus has the outer class of the
standard generator.
The element $n_0$ normalizes $S$, inverts $T$, and centralizes
$K$. Its return therefore acts on $(\lambda,j)$ by simultaneous
inversion, exactly the identification in
\eqref{eq:triality-three-labels}.
The congruence $q^3\equiv\epsilon\pmod m$ checks the same return
on labels.
The element $a_0$ stabilizes $S$ and maps to a generator
of $\Out(G)$. Identifying $G$ with its inner automorphism
group therefore gives
\[
       N_{\Aut(G)}(S)=N_G(S)\langle a_0\rangle.
\]
An element stabilizing $B_{[\lambda]}$ has the form
$\operatorname{Int}(n)a_0^d$ with $n\in N_G(S)$ and
$[\lambda^{p^{-d}}]=[\lambda]$.
Inner automorphisms of $N_G(S)$ fix the characters on
both sides, and the displayed parameter action commutes
with $\Omega_{[\lambda]}$. Hence this bijection is
$\Aut(G)_{B_{[\lambda]},S}$-equivariant.

\begin{proof}[Proof of Theorem~\ref{thm:triality}]
For a nondefining odd prime, the cyclic-defect case was cited
above.  Lemma~\ref{lem:triality-abelian-map} covers all remaining
abelian-defect blocks.  The classification leaves only the
full-defect three-blocks, for which
$\Omega_{[\lambda]}$ is the required equivariant
Alperin--McKay bijection at the actual defect normalizer.
Apply \cite[Lemma~7.1(i)]{BR22} in each case.
The defining-prime result completes the proof.
\end{proof}

\section{Completion of the verification}\label{sec:completion}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $G_2(q)$ with $q\geq5$, the nondefining odd-prime
blocks of noncyclic defect consist of the toral blocks
treated in Section~\ref{sec:g2} and the principal
three-block. Their correspondences are to the actual
defect normalizer and are equivariant for its full block
stabilizer. Proposition~\ref{prop:cyclic} supplies iAM.
The two smaller values $q=3,4$ use the separate
universal-cover verification specified there.

For $ {}^3D_4(q)$, Theorem~\ref{thm:triality} treats
all nondefining odd-prime blocks of noncyclic defect,
including $q=2$ and the complete field-triality action.
In both families the defining-prime and cyclic-defect
results in Section~\ref{sec:criterion} complete the
list of blocks.
\end{proof}

\appendix
\section{\texorpdfstring{Chevalley representatives in type $D_4$}{Chevalley representatives in type D4}}\label{sec:rootlifts}

Take an orthonormal basis $\varepsilon_1,\ldots,\varepsilon_4$
for the Euclidean root space and set
\[
 r_1=\varepsilon_1-\varepsilon_2,\quad
 r_2=\varepsilon_2-\varepsilon_3,\quad
 r_3=\varepsilon_3-\varepsilon_4,\quad
 r_4=\varepsilon_3+\varepsilon_4.
\]
The remaining positive roots, in order, are
\[
\begin{gathered}
r_1+r_2,\quad r_2+r_3,\quad r_2+r_4,\\
r_1+r_2+r_3,\quad r_1+r_2+r_4,\quad r_2+r_3+r_4,\\
r_1+r_2+r_3+r_4,\quad r_{12}=r_1+2r_2+r_3+r_4.
\end{gathered}
\]
Let $e_1,e_2,e_3,e_4,f_1,f_2,f_3,f_4$ be the hyperbolic
basis of the eight-dimensional vector representation,
with quadratic form
\[
 \mathcal Q\Bigl(\sum_i a_i e_i+\sum_i b_i f_i\Bigr)
       =\sum_i a_i b_i.
\]
Its polar form satisfies $\langle e_i,f_j\rangle=\delta_{ij}$.
Write $E_{ij}$ for the matrix units in this ordered basis.
The root matrices are
\[
\begin{aligned}
 x_{\varepsilon_i-\varepsilon_j}(t)
   &=I+t(E_{ij}-E_{4+j,4+i}) &&(i\ne j),\\
 x_{\varepsilon_i+\varepsilon_j}(t)
   &=I+t(E_{i,4+j}-E_{j,4+i}) &&(i<j),\\
 x_{-\varepsilon_i-\varepsilon_j}(t)
   &=I+t(E_{4+j,i}-E_{4+i,j}) &&(i<j).
\end{aligned}
\]
For each root $r$, put
$n_r=x_r(1)x_{-r}(-1)x_r(1)$ and $h_r(-1)=n_r^2$.
These are the images of the corresponding elements of
the simply connected group.

\begin{lemma}\label{lem:rootlifts}
Let $u=h_1h_3h_4n_2$, $v=h_2n_1n_3n_4$ and
$n_0=n_1n_3n_4n_{12}$. Then
\[
       u^2=v^2=n_0^2=1,\qquad (uv)^3=n_0,
       \qquad [n_0,u]=[n_0,v]=1.
\]
The elements are fixed by pinned triality and by the
prime-field map. The group $\langle u,v\rangle$ is a
complement of order twelve for the two tori in
Section~\ref{sec:triality}.
\end{lemma}

\begin{proof}
Multiplication of the displayed root matrices gives the
following signed images of the basis vectors:
\[
\begin{array}{c|rrr}
 &u&v&n_0\\\hline
e_1&-e_1&e_2&-f_1\\
e_2&-e_3&e_1&-f_2\\
e_3&-e_2&f_3&-f_3\\
e_4&e_4&-f_4&-f_4\\
f_1&-f_1&f_2&-e_1\\
f_2&-f_3&f_1&-e_2\\
f_3&-f_2&e_3&-e_3\\
f_4&f_4&-e_4&-e_4
\end{array}
\]
Applying the columns successively proves all the stated
relations in the vector representation, over the integers
and hence in every characteristic. The Weyl images of
$u$ and $v$ are $s_{r_2}$ and $s_{r_1}s_{r_3}s_{r_4}$.
They generate the triality-fixed Weyl group $D_{12}$.
The vector images therefore generate a group of order twelve.

To lift the relations to the simply connected group,
observe that the three outer simple root subgroups
commute and pinned triality permutes them cyclically.
The highest root $r_{12}$ is fixed by triality. On its
integral root subgroup the pinned automorphism has a sign
$\delta\in\{1,-1\}$; its order three gives $\delta^3=1$,
hence $\delta=1$. It therefore fixes $n_{12}$.
Thus $u,v,n_0$ are all triality-fixed. A word in them
whose vector image is the identity is a triality-fixed
element of the central kernel. In odd characteristic,
triality cyclically permutes the three nonidentity
elements of the centre of $\operatorname{Spin}_8$, corresponding
to the three outer fundamental-weight classes modulo the root lattice;
in characteristic two the centre has only the identity
as a geometric point. The word is therefore the identity.
This proves the relations in $\mathbf G$. They bound
$|\langle u,v\rangle|$ by twelve; its Weyl image has order
twelve, so the map to $D_{12}$ is an isomorphism.
This proves the complement assertion.
The matrix representatives and the root
words are defined over the prime field, completing the proof.
\end{proof}

\section{Reproducible finite checks}\label{sec:checks}

The \href{https://github.com/tqyqiqi1509/inductive-alperin-mckay-g2-3d4-computations/tree/f083ebfc1fdf01f79e7268830db6080d274e6066/computations}{\textcolor{magenta!65!black}{\textbf{computational supplement on GitHub}}} contains the Python source,
recorded JSON output, and a runner for the exact matrix
and root calculations in this paper. The block
classification, ordinary character parametrizations,
and inductive criterion are supplied by the proofs and
cited theorems in the main text.

For $G_2$, the program generates the twelve integral
matrices from Section~\ref{sec:g2}, verifies their
relations and entries, and checks their reductions
modulo three and five. Since two distinct entries in
$\{0,1,-1\}$ have nonzero difference of absolute value
at most two, the entry calculation proves faithful
reduction for every odd prime.

For triality, the programs check
\eqref{eq:triality-action} and
\eqref{eq:triality-fixed-commutator} by exact enumeration
for $1\leq a\leq4$, together with the twelve complement
actions and the three invariant dual characters. They also
check the twenty-four $D_4$ roots against the displayed
restriction map, and evaluate the return congruences
for the recorded prime powers. A separate root-lattice
calculation verifies the Smith invariants of the fixed-torus
matrix and checks the coordinate formulas at the recorded
integer specializations. The additional standard-library program reconstructs
the eight-dimensional Chevalley root matrices and verifies
the complete signed-image table in
Appendix~\ref{sec:rootlifts}. It also checks the torus
coordinate formulas at the recorded integer specializations
and the dual-coordinate restriction map.
The uniform arguments in the text explain
their validity for all relevant prime powers.

\end{document}